\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Gaussian Fluctuations of the Mean-Field Traveling Salesman and Minimum Matching Costs},pdfauthor={Tom Light}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathcal N}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\eps}{\varepsilon}
\newcommand{\law}{\xrightarrow{\ \mathrm d\ }}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\calM}{\mathcal M}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks
\title{\bfseries Gaussian Fluctuations of the Mean-Field Traveling\\ Salesman and Minimum Matching Costs}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
Consider the cost of the shortest Hamilton cycle and that of the minimum perfect matching on a complete undirected graph with independent identically distributed edge lengths. Suppose the distribution function is asymptotic to $a x^d$ at zero, with $a,d>0$, and some positive moment is finite. We prove a joint central limit theorem for the two costs centered by their expectations. Their limiting covariance matrix is positive definite and depends only on $d$ after rescaling. We first prove a uniform bound on the cost of joining an arbitrary collection of inexpensive paths into a tour. This gives moment bounds for the long edges of an optimal tour. We then identify the local limit of the optimal edge indicators and use them to approximate the increments of a cost martingale. For lengths uniform on $[0,1]$, the limiting variance of each centered cost multiplied by $\sqrt n$ is between $3.7327078940$ and $3.7327078942$ for tours and equals $2(\zeta(2)-\zeta(3))$ for matchings.
\end{abstract}

\section{Introduction}

Let $K_n$ be the complete undirected graph on $n$ vertices. Give the unordered edges independent lengths with a common distribution function $F$ on $[0,\infty)$. We assume
\begin{equation}\label{assum}
 F(x)\sim a x^d\quad(x\downarrow0),\qquad a,d>0,\qquad
 \int x^\eta\,\dd F(x)<\infty\quad\text{for some }\eta>0 .
\end{equation}
The exponent $d$ is called the pseudo-dimension. It need not be an integer. Denote the minimum cost of a Hamilton cycle by $T_n$ and, for even $n$, the minimum cost of a perfect matching by $M_n$. Both costs use the same lengths. We take $n$ sufficiently large for the required moments of these costs to exist, as justified in Corollary~\ref{long}.

In Section 5 of his 2014 International Congress of Mathematicians contribution, Chatterjee \cite{Cha} asks whether the local structure of mean-field optimization can lead to a normal approximation for traveling salesman and matching costs via approximate independence of small perturbations. We study the complete-graph version. Our argument uses martingale differences and gives convergence without a quantitative rate. The Euclidean and lattice models in the same section are separate questions.

\begin{theorem}\label{main}
Under \eqref{assum}, for even $n$,
\begin{equation}\label{joint}
 \frac{(an)^{1/d}}{\sqrt n}
 \begin{pmatrix} M_n-\E M_n\\ T_n-\E T_n\end{pmatrix}
 \ \law\ \N(0,\Sigma_d).
\end{equation}
The covariance matrices on the left converge to the positive definite matrix $\Sigma_d$ given by \eqref{formula}. The conclusion for $T_n$ alone holds along all integers $n\to\infty$.
\end{theorem}

For exponential lengths of mean one, or uniform lengths on $[0,1]$, the multiplier is $\sqrt n$. In particular
\[
 n\Var T_n\longrightarrow (\Sigma_1)_{22}>0,\qquad
 \sqrt n(T_n-\E T_n)\ \law\ \N(0,(\Sigma_1)_{22}).
\]
Section~\ref{explicit} gives a deterministic integral for each limiting variance. In particular $(\Sigma_1)_{11}=2(\zeta(2)-\zeta(3))$ and $(\Sigma_1)_{22}\approx3.732708$. Theorem~\ref{perturb} describes the asymptotic independence of the cost changes on finitely many specified vertex-disjoint edges. Theorem~\ref{stable} shows that, with high probability, arbitrary changes to these costs preserve all selected edges at a separate fixed vertex and in its local neighborhood.

The centering in \eqref{joint} is the finite-size expectation. Replacing it by a first-order cost asymptotic would require control of the bias on the fluctuation scale.

\subsection{Background}
The predictions of M\'ezard and Parisi \cite{MP} concern the cost of the optimal solution in the random link model. Aldous \cite{Ald} developed the analysis on the Poisson weighted infinite tree for the random assignment problem. W\"astlund \cite{Was,Was2}, Parisi and W\"astlund \cite{Was3}, and Larsson \cite{Lar} obtained fundamental first-order results for mean-field tours and matchings. The simulations of Percus and Martin \cite{PM} suggested Gaussian fluctuations for tours in pseudo-dimension two. For matching in pseudo-dimension one, Malatesta, Parisi and Sicuro \cite{MPS} predicted Gaussian fluctuations and computed a variance by the replica method. Our coefficient in \eqref{matchconst} agrees with their prediction after accounting for the vertex count.

Several distinct tree questions enter this problem. Khandwawala \cite{Kha} and Salez \cite{Sal} study distributional equations. The question whether a tree determines its messages is called endogeny. See Bandyopadhyay \cite{Ban}, Kleptsyn and Triestino \cite{KT}, and Murthy's project description \cite{Mur}. That description highlights the further step of identifying the finite optimum. D'Achille et al.\ \cite{DAG} use invariant factors in a high-dimensional Euclidean limit. In Sections~\ref{tree}--\ref{finite} we prove the tree statements used here, including the uniqueness of optimal incident edges and the transfer to a single finite cycle.

Cao \cite[Theorems 2.2 and 2.3]{Cao} established central limit theorems for fixed-penalty diluted matching and for edge cover. A fixed penalty permits unmatched vertices. Passing to a perfect matching requires control of the fluctuation error as that restriction is removed. D'Ambrosio \cite{DAm} studies the cost of near-optimal matchings as a function of overlap. Mordant \cite{Mor} studies the bipartite assignment problem. Kenter \cite{Ken} studies the gap between assignment and the directed tour in an independent cost matrix. The two directions of an edge here have the same cost. For planar random points, Su \cite{Su} reports joint Gaussian limits via a boundary comparison method. Here the edge lengths on the ordinary complete graph are independent, and the tour must be a single cycle.

\subsection{Outline}
We multiply each length by $(an)^{1/d}$, so that the typical selected length is of constant order. As one edge cost varies, the optimum is the lower envelope of two affine functions of slopes zero and one. Its increments are integrals of the edge selection indicator in the cost coordinate. We use this identity in three steps.

First, a path rotation argument in the spirit of P\'osa \cite{Posa} bounds the cost of completing a forest of $k$ paths by $C k\log^{1+1/d}(\ee n/k)$. It holds simultaneously for all inexpensive path forests, including ones chosen after the entire graph has been seen. Removing the $k$ longest edges of an optimal tour and completing the resulting forest bounds the sum of those lengths. The same argument applies to partial matchings. For earlier work on the relation between tours and cycle covers in random symmetric instances, see Frieze \cite{Fri}.

Second, we prove that the incident edges selected at a typical vertex converge locally to a measurable function of a Poisson weighted infinite tree. For tours the limiting constraint has degree two. We prove uniqueness among invariant optimizers and show why the finite connectivity constraint gives this same limit.

Third, we expose edge lengths in a uniformly random order. The preceding results approximate the Doob martingale differences in mean square by differences computed in bounded neighborhoods. Two conditional copies give the predictable variance. Four copies show that it concentrates. The method requires no rate of convergence of the local approximation.

\section{A uniform completion bound}\label{completion}

\subsection{Length coordinates}
Let $Z_e$ be independent standard exponentials and couple the scaled edge lengths by
\begin{equation}\label{quantile}
 X_e=(n Z_e)^{1/d},\qquad
 W_e=q_n(X_e),\qquad q_n(x)=(an)^{1/d}F^{-1}(1-\ee^{-x^d/n}),
\end{equation}
with the left quantile and $q_n(0)=0$. Write $\mu(\dd x)=d x^{d-1}\dd x$ on $(0,\infty)$. Then
\begin{equation}\label{uniform}
 \Prb(X_e\in\dd x)=n^{-1}\ee^{-x^d/n}\mu(\dd x),\qquad
 \sup_{0<x\le C(\log n)^r}|q_n(x)/x-1|\longrightarrow0
\end{equation}
for any fixed $C,r>0$. To see the uniform statement, set $u=1-\exp(-x^d/n)$. Then $nu/x^d\to1$ uniformly on the indicated interval, and for all sufficiently small $u>0$,
\[
 \left(\frac{u}{a(1+\eps)}\right)^{1/d}
 \le F^{-1}(u)\le
 \left(\frac{u}{a(1-\eps)}\right)^{1/d}
 \qquad (0<\eps<1).
\]
These inequalities follow by inverting the two bounds in \eqref{assum}, including at jumps. To break ties, minimize a secondary sum of i.i.d.\ uniform $[0,1]$ edge labels independent of the $X_e$. Two distinct edge sets almost surely have different secondary sums, simultaneously for all sets at fixed $n$. Use the same labels for all changes of costs. This convention preserves vertex exchangeability and leaves the costs unchanged.

For $b=1,2$ let $O_{n,b}$ denote the minimizing edge set for the matching and tour respectively, and let $L_{n,b}=\sum_{e\in O_{n,b}}W_e$. We use $b=1$ only for even $n$. Put
\[
 \ell_k=\log(\ee n/k),\qquad \gamma=1+1/d .
\]
A path forest spans all vertices and can include isolated vertices, each regarded as a path. The deficit $k$ is its number of paths. For a partial matching the deficit is half the number of unmatched vertices. Completing a configuration permits changing its existing edges.

\begin{lemma}\label{repair}
Given $D>0$ and $K_0>0$, there are constants $C$ and $K\ge K_0$ such that, with probability at least $1-n^{-D}$ for all sufficiently large $n$, both statements below hold simultaneously.
\begin{enumerate}
\item Both applicable optimal costs $L_{n,b}$ are at most $Kn/2$.
\item Every path forest or partial matching of scaled cost at most $Kn/2$ and deficit $k\ge1$ can be completed to a tour or a perfect matching, respectively, at additional cost at most $C k\ell_k^\gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
In an equivalent construction, take independent variables $E_{e,i}$, $i=1,2$, of mean $2n$ and exponential law, and set $nZ_e=\min_i E_{e,i}$. For a large constant $B$ form $G_i(k)$ from the edges with $E_{e,i}\le B\ell_k$. Each such edge costs at most $2(B\ell_k)^{1/d}$ by \eqref{uniform}. Our searches use the first layer to produce candidate links. We use the second layer once per candidate set in a union bound over deterministic configurations. Put
\[
 R_k=\lceil 6\ell_k\rceil,\qquad \alpha=1/100 .
\]

\paragraph{Expansion.}
With probability at least $1-n^{-D-2}$, for every $k$ and every pair of sets $S\subseteq U$ with $k/2\le s=|S|\le\alpha n$ and $|U|\le7s$, the first graph has more than
\begin{equation}\label{expand}
                       (10R_k+20)s
\end{equation}
edges between $S$ and $U^c$. Indeed its edge probability is at least $B\ell_k/(3n)$ for large $n$. The mean count is at least $Bs\ell_k/4$. For sufficiently large $B$ the probability of failure is at most $\exp(-Bs\ell_k/32)$ by the binomial lower tail bound. For example, $10R_k+20\le90\ell_k$, so the threshold is at most half the mean for $B\ge720$. There are at most $\exp(C_0s\log(\ee n/s))$ pairs of sets. Since $\log(\ee n/s)\le 2\ell_k$ and $s\ell_k\ge c\log n$ in this range, a union bound over $s,k$ and the pairs gives the assertion with $B$ large depending on $D$.

\paragraph{Moving an endpoint.}
Fix an unweighted configuration $H$ of deficit $k$. Within this step, each new edge used in a search must belong to $G_1(k)$ and lie outside both the original $H$ and the current configuration. A move preserves $k$ and changes the moving endpoint. A final link reduces $k$ by one, closing a tour when the forest consists of a single spanning path.

For a matching start at an unmatched vertex $u$. An edge $uv$ to another unmatched vertex ends the step. If $v$ is matched to $w$, add $uv$ and delete $vw$, making $w$ the new unmatched vertex. We can keep one specified unmatched vertex fixed by starting at any other one and ending the step if we reach the specified vertex.

For a path forest, start at a path endpoint $u$. We may specify a fixed endpoint $x$. When $k>1$ we then start in a different path and require the moving endpoint to stay outside the path of $x$. For $k=1$ we start at the other end of the spanning path.
\begin{itemize}
\item[$\bullet$] An edge from $u$ to an endpoint in another path joins the paths and ends the step. The edge between the ends of the spanning path closes a tour when $k=1$.
\item[$\bullet$] If $v$ is interior to the path of $u$ and $uv$ is not present, add $uv$ and remove the edge $vw$ toward $u$ on the old path. The path now has endpoint $w$ and retains its opposite endpoint.
\item[$\bullet$] If $v$ is interior to a different path, add $uv$ and cut one of the two old edges $vw$ at $v$. The component on the $w$ side has endpoint $w$, which becomes the moving endpoint. If $v$ belonged to the path of the fixed $x$, cut on the side away from $x$. The new moving endpoint is then outside the new path of $x$.
\end{itemize}
Both moves again give a path forest. In the same-path case the deleted edge lies on the cycle just created. In the different-path case two components are replaced by two paths, one of which may be a singleton. Isolated vertices are eligible endpoints. Ignore a link to the opposite endpoint of the same path when $k>1$.

\paragraph{Many choices of endpoints.}
In the first search, allow every eligible starting vertex. In the second, start in a witness attained by the first search, with the endpoint $x$ fixed. The initial set in each search has size at least $k/2$. Indeed with $x$ fixed there are $2k-1$ other unmatched vertices for a matching, at least $k-1$ eligible vertices for a forest with $k>1$, and one for a spanning path. For a given search write $H_0$ for its initial configuration, and $S_j$ for the union of all moving endpoint positions reachable within $j$ moves. For each $u\in S_j$ keep a witness that attains $u$. Each witness may be different. Even in the second search it is the original $H$ that is excluded as a source of new links.

Suppose no final link has been found. For $j<R_k$ and $s=|S_j|\le\alpha n$ we claim $|S_{j+1}|\ge2s$. Otherwise set
\[
 U=S_j\cup N_{H_0}(S_{j+1}),\qquad
 |U|\le s+2|S_{j+1}|\le 5s,
\]
where $N_{H_0}$ takes all neighbors. At each $u$ exclude the at most $3j$ vertices touched by moves of its witness since $H_0$, its neighbors in $H$ and in that witness, and its opposite endpoint if applicable. This removes at most $(3j+5)s$ candidate edges from $S_j$ to $U^c$. By \eqref{expand} there is still a first-layer edge $uv$ with $v\notin U$. Either it ends the step, or the prescribed move gives $w\in S_{j+1}$. In the latter case $v$ was untouched in the witness, so the edge $vw$ being cut belongs to $H_0$, contradicting $v\notin U$. The proof uses a common $H_0$ only within one search. Since $2^{R_k}k/2>\alpha n$, at least $\alpha n$ positions are available unless the step has ended.

For each resulting endpoint $x$ fix its witness and run the second search keeping $x$ fixed. This gives at least $\alpha n$ choices $y$ for each $x$ unless a step has already succeeded. Each pair $xy$ completes a step in its witness. For a forest with $k>1$ the endpoints are on different paths, and for $k=1$ they are the two ends of a spanning path. After removing duplicates and edges of $H$, we retain at least $\alpha^2 n^2/2-n\ge c_0 n^2$ unordered pairs for $c_0=\alpha^2/4$ and large $n$. The endpoints of each pair are nonadjacent in its witness (take $n\ge3$ for the spanning path). This collection can be chosen using only $H$ as an unweighted configuration and the first graph off $H$. In particular, all searches can use deterministic tie rules.

\paragraph{Uniformity in the initial configuration.}
For a \emph{deterministic} $H$ let $\mathcal A_H$ be the $\sigma$-field generated by the two layers on $H$ and the first layer off $H$. The set $\mathcal B_H$ of proposed unordered pairs outside $H$ is $\mathcal A_H$-measurable. Put $\mathcal B_H=\varnothing$ if a search ends the step or fails to reach the required size. For any budget $Kn$, independence of the second layer off $H$ gives
\begin{align*}
 &\Prb\{W(H)\le Kn,\ |\mathcal B_H|\ge c_0 n^2,\ 
                          \mathcal B_H\cap G_2(k)=\varnothing\}\\
 &\hspace{1cm}=\E\left[\ind_{\{W(H)\le Kn,\ |\mathcal B_H|\ge c_0 n^2\}}
            \exp\{-B\ell_k|\mathcal B_H|/(2n)\}\right]\\
 &\hspace{1cm}\le \Prb\{W(H)\le Kn\}\exp\{-c_0 B\ell_k n/2\},
\end{align*}
where $W(H)=\sum_{e\in H}W_e$. On the common expansion event the searches must either complete a step or produce enough pairs. Thus the displayed probabilities, summed over fixed $H$, together with the single expansion failure probability, bound failure for any data-dependent starting configuration.

A successful step uses at most $2R_k+1$ new edges. Its cost increase is at most $C_1B^{1/d}\ell_k^\gamma$. Fix $C_2=C_2(d)$ such that for every $k$,
\[
 \sum_{j=1}^k C_1\ell_j^\gamma\le C_2 k\ell_k^\gamma .
\]
This follows by grouping the indices $k2^{-i-1}<j\le k2^{-i}$. Choose $K=4C_2B^{1/d}$, choosing $B$ large enough that $K\ge\max(1,K_0)$.

We only need to count configurations of scaled cost at most $Kn$. By \eqref{assum}, $\Prb(W_e\le t)\le C_F t^d/n$ for all $t>0$, with a constant enlarged away from zero. Integration gives $\E\exp(-W_e/K)\le C_F'K^d/n$. Thus the expected number of \emph{all} edge sets of size at most $n$ and cost at most $Kn$ is bounded by
\begin{equation}\label{entropy}
 \ee^n\sum_{r=0}^n \binom{\binom n2}{r}
       (C_F' K^d/n)^r
 \le \ee^n\sum_{r=0}^n (C_F' K^d n)^r/r!
 \le \exp\{C_3 n(1+\log B)\}.
\end{equation}
For the last inequality one can enlarge $C_F'$ to one or more and bound the sum by $n+1$ times its last term. Here $C_3$ is independent of $B$, since $K^d=(4C_2)^d B$ and $n!\ge(n/\ee)^n$. The event that a fixed edge set has low cost uses only its own variables. Multiplying \eqref{entropy} by the second-layer failure bound and summing over the two types and $k$ gives an exponentially small probability for $B$ sufficiently large.

We therefore have a successful step for every needed configuration on one event. Starting from cost at most $Kn/2$, the cumulative cost increase at any stage is at most $C_2 B^{1/d}n$ by the sum bound with $k=n$. Thus each stage remains within the budget $Kn$. The same sum bound at the starting deficit gives the claimed completion cost. Starting from the empty edge set gives the asserted bounds for the optima.
\end{proof}

\begin{corollary}\label{long}
For $b=1,2$ and any $D>0$, there is a constant $C$ such that with probability at least $1-n^{-D}$ the $k$th largest selected $W_e$ and the $k$th largest selected $X_e$ are both at most $C\ell_k^\gamma$ for every $1\le k\le|O_{n,b}|$. Moreover
\begin{equation}\label{tail}
 \lim_{A\to\infty}\limsup_n\frac1n
 \E\sum_{e\in O_{n,b}}(1+W_e^2+X_e^2)\ind_{\{X_e>A\}}=0.
\end{equation}
For all sufficiently large $n$ we have $\E L_{n,b}^4=O(n^{C_4})$ for a fixed $C_4$.
\end{corollary}
\begin{proof}
Remove the $k$ most expensive edges from the optimum. Its remaining cost is at most $Kn/2$ on the event of Lemma~\ref{repair}. Completion and optimality bound the sum of the removed lengths by $C k\ell_k^\gamma$. This proves the bound for $W$. Monotonicity of $q_n$ and \eqref{uniform} on a sufficiently large polylogarithmic interval give the bound for $X$ as well. In detail, if the $k$th largest $X$ exceeded $3C\ell_k^\gamma$, then at least $k$ selected $W$'s would exceed $C\ell_k^\gamma$ for large $n$. This uses the uniform lower bound at $3C\ell_k^\gamma$ and applies even if several selected $W$'s coincide.

To handle the exceptional event, take a fixed integer $m$ with $m\eta>4$. For large $n$ there exist $m$ edge-disjoint Hamilton cycles, by repeatedly applying Dirac's theorem while the minimum degree is at least $n/2$. Taking alternate edges gives disjoint perfect matchings when $n$ is even. The minimum over these $m$ candidate costs is at most $n(an)^{1/d}$ times the minimum of their maximum unscaled lengths. The latter minimum has tail at $t>0$ at most $\min(1,C n t^{-\eta})^m$ by independence. Integration at the split point $(Cn)^{1/\eta}$ gives $\E L_{n,b}^4=O(n^{4+4/d+4/\eta})$. Also $\E\max_e X_e^4\le\binom n2 n^{4/d}\Gamma(1+4/d)$. The normalized sum in \eqref{tail} is bounded by $1+L_{n,b}^2/n+\max_e X_e^2$. Its second moment thus has a polynomial bound independent of $D$, so Cauchy--Schwarz removes the exceptional event for sufficiently large $D$.

 On the good event order the selected edges by $X$ and use the integrable bound $C(1+\log^{2\gamma}(\ee/u))$ for $u=k/n$. The tail in \eqref{tail} then tends to zero by integration at $u=0$.
\end{proof}

\section{Messages on the Poisson weighted infinite tree}\label{tree}

Let $\T$ be a rooted tree in which each vertex independently has a Poisson process of child edge lengths with intensity $\mu(\dd t)=d t^{d-1}\dd t$ on $(0,\infty)$. Order children by increasing length. All balls of finite graph radius using edges of bounded length are almost surely finite. We need the following assertion for $b=1,2$. The proofs include the range $0<d<1$, in which the intensity is unbounded at zero.

\begin{proposition}\label{messages}
There is a measurable real function $Y_b$ of $\T$ with finite moments of all positive orders, satisfying almost surely
\begin{equation}\label{recursion}
 Y_b(\T)=\mathop{\mathrm{min}}\nolimits^{(b)}_{i\ge1}
               \{t_i-Y_b(\T_i)\}.
\end{equation}
Here $t_i$ are the child lengths, $\T_i$ are the rooted child trees, and $\mathrm{min}^{(b)}$ is the $b$th smallest value. The law of $Y_b$ is atomless and has full support.
\end{proposition}

\subsection{Existence of a marginal law}
Suppress $b$ temporarily. Let $h_1(v)=\ee^{-v}$, $h_2(v)=(1+v)\ee^{-v}$ and $h=h_b$. If the children have independent messages of law $\nu$ with $\E Y_+^d<\infty$ independent of the $t_i$, the number of scores $t_i-Y_i$ at most $x$ is Poisson with mean
\begin{equation}\label{H}
 H(x)=\E(x+Y)_+^d
     =\int_0^\infty S(t-x)\,\mu(\dd t),\qquad S(y)=\Prb(Y>y),\quad Y\sim\nu .
\end{equation}
Thus the required tail equation is $S(x)=h(H(x))$.

First clip the output of the recursion to $[-L,L]$. The induced map on probability laws on this compact interval is continuous for weak convergence, since the input integrals in \eqref{H} are continuous for each fixed $x$ and the output tail is $h(H(x))$ for $-L<x<L$. Although there can be atoms at the endpoints, the interior output tails determine the whole law by one-sided limits. Weak compactness and the Schauder--Tychonoff fixed point theorem give a fixed law. Until we remove clipping, $S,H,Y$ refer to such a law.

Set $m=H(0)$ and $p=S(0)=h(m)$. We claim that $m$ is bounded independently of $L$. The function $H$ is locally absolutely continuous by Tonelli applied to the derivative of the positive power. With $c_d=\min(1,2^{d-1})$, for almost every $0<x<L$,
\[
 H'(x)=\int_{y>-x} d(x+y)^{d-1}\nu(\dd y)
       \ \ge\ c_d d x^{d-1}(p-S(x)).
\]
Here the lower bound uses only $0<y\le x$. Consequently
\begin{equation}\label{tight}
 c_d\int_0^L (p-S(x)) S(x)\,\mu(\dd x)
 \le \int_0^L H'(x)h(H(x))\,\dd x
 \le \int_m^\infty h(v)\,\dd v\le 2p .
\end{equation}

Suppose along some sequence that $m\to\infty$. Let $r=(m/(2p))^{1/d}<L$, since $m\le p L^d$. We have $\int_r^L S(x)\mu(\dd x)\ge m/2$. Hence $S(r)>p/2$ for large $m$, or else \eqref{tight} would give $c_d pm/4\le2p$. Also $\Prb(Y>(4m/p)^{1/d})\le p/4$. The interval $(r,8^{1/d}r]$ thus carries mass at least $p/4$. On this interval $y^d-(y-r/2)^d\ge c'_d r^d$, by compactness after division by $r$. Integrating this difference over that interval saves at least $c'_d p r^d/4=c'_d m/8$ in passing from $H(0)$ to $H(-r/2)$. Thus
\[
 H(-r/2)\le (1-c''_d)m,\qquad
 H(r)\ge (r/2)^d S(-r/2).
\]
In particular $H(r)/m\to\infty$, since $S(-r/2)/p\ge h((1-c''_d)m)/h(m)\to\infty$. This contradicts $S(r)>p/2$ and proves the claim.

Now $p$ is bounded below. The bound $H(x)\ge p x^d$ for $x>0$ gives $S(x)\le C\exp(-c x^d)$ uniformly. Also $H(-x)\le \E[Y_+^d\ind_{\{Y>x\}}]\le C\exp(-c' x^d)$ and $1-h(v)\le v$. These bounds control the negative tail too, using $\Prb(Y<-x)$ at a clipping endpoint. A subsequential limit as $L\to\infty$ satisfies \eqref{H} and $S=h(H)$ first at every continuity point of the limiting tail, by uniform integrability, and then everywhere by right continuity of the tail and continuity of $H$. It has the same tail bounds. Since $S(x)>0$ for every finite $x$, $H$ is strictly increasing, and the assertion on support and absence of atoms follows.

\subsection{The tree determines the message}
Using this marginal law, put independent messages at depth $j$ and compute upward, with independent edge processes at the earlier levels. The laws restricted to earlier levels are consistent by the recursion. The extension theorem gives a joint process of messages and lengths on the tree. Conditional on the full tree, take two independent copies of the message process, with root messages $Y,\widetilde Y$. The pairs at the child roots are independent copies of the root pair and independent of the child lengths. Indeed the marked child subtrees have a product law independent of the root point process. Given the unmarked subtrees, the conditional distribution of the messages below the root is the product of the corresponding conditional laws. The assertion follows on cylinder sets and hence for the countable family. We will show $Y=\widetilde Y$ almost surely.

Write
\[
 e(x)=\Prb(Y>x,\widetilde Y\le x),\qquad
 z(x)=\int_0^\infty e(t-x)\,\mu(\dd t).
\]
The three counts of child scores at most $x$ in both copies, in only the first, and in only the second, are independent Poisson variables of means $H-z,z,z$, respectively. In particular $0\le z\le H$. With arguments $x$ suppressed, the two cases give
\begin{equation}\label{biv}
 e=
 \begin{cases}
  \ee^{-H}(1-\ee^{-z}),& b=1,\\
  \ee^{-H}\{1+H-\ee^{-z}(1+H+z+z^2)\},& b=2.
 \end{cases}
\end{equation}
Let $\psi=-h'$. In both cases $e\le\psi(H)z$ with strict inequality for $z>0$. For $b=2$, with $H$ fixed the derivative of the second expression with respect to $z$ equals $\ee^{-H-z}(H-z+z^2)$, strictly below $H\ee^{-H}$ for $0<z\le H$. Indeed $H-z+z^2\le H(1+z)<H\ee^z$.

The measure $H'(x)\dd x$ gives equality upon integration of the two sides of this inequality. Indeed, $g=-S'=\psi(H)H'$ is the density of $\nu$, and
\begin{align}
 \int_\R H'(x)\psi(H(x))z(x)\,\dd x
 &=\int_\R e(y)\int_{x>-y} d(x+y)^{d-1}g(x)\,\dd x\,\dd y
 =\int_\R e(y)H'(y)\,\dd y . \label{duality}
\end{align}
The last integral is bounded by $\int S H'=\int_0^\infty h(v)\dd v=b$. Also $H'>0$ almost everywhere. It follows that $z=0$ almost everywhere and hence $e=0$ almost everywhere by \eqref{biv}. Atomlessness of both marginals gives continuity of $e$, so the identity holds at every threshold. If $p_x$ denotes the conditional probability of $Y>x$ given the tree, then $\E[p_x(1-p_x)]=e(x)=0$. Applying this at all rational $x$ shows that the conditional law is a point mass. A measurable version of the root message, for instance its conditional expectation, then satisfies \eqref{recursion} simultaneously at all vertices by countability. This proves Proposition~\ref{messages}.

\section{Uniqueness of the optimal incident edges}\label{unique}
We describe the symmetry used in passing from a finite optimum to the tree. A rooted weighted graph with additional edge marks is called invariant here if for every nonnegative measurable $f$ of the marked graph and an ordered adjacent pair,
\begin{equation}\label{mtp}
 \E\sum_{v\sim o} f(G,o,v)=\E\sum_{v\sim o} f(G,v,o).
\end{equation}
The two arguments in the ordered pair specify the roots for evaluating $f$. No separate root mark is retained. The identity holds for a uniform root in a finite graph. For the unmarked tree it follows from the Poisson summation formula. More precisely, the measure in the left side is obtained by taking two independent copies of $\T$, joining their roots by an edge of length $t$ and integrating against $\mu(\dd t)$. This description, also called the edge Palm measure, follows by singling out one point in the root process. It is symmetric in the two copies. Any measurable edge marks defined without distinguishing an original root preserve \eqref{mtp}. We always discard the original indexing of children. A rooted component can be encoded canonically by ordering children by increasing length at each vertex, with the edge to the new parent omitted. All functions below use this convention.

For an oriented edge $uv$ use $Y_{u\to v}$ for the message on the component of $u$ after deleting the edge, rooted at $u$. Put
\begin{equation}\label{factor}
 R_u(v)=t_{uv}-Y_{v\to u},\qquad
 s_{uv}=t_{uv}-Y_{u\to v}-Y_{v\to u},\qquad
 \calM_b=\{uv:s_{uv}<0\}.
\end{equation}
The preceding two-tree description justifies the recursion for both orientations at almost every incident edge. Any property of a rooted marked graph holding almost surely at the root holds almost surely at every vertex. In \eqref{mtp} take $f$ to be the indicator of failure at the second vertex and restrict to edges of length at most an integer. Then increase the cutoff and iterate over graph distance. Scores at each vertex have no ties and have finite order statistics. The condition $s_{uv}<0$ says exactly that $R_u(v)$ is among the $b$ smallest scores at $u$, because $Y_{u\to v}$ is the $b$th smallest score excluding $v$. Hence $\calM_b$ has degree $b$ everywhere. Its mean incident cost divided by two is
\begin{equation}\label{beta}
 \beta_b=\frac12\int_0^\infty t\,\Prb(Y_b+\widetilde Y_b>t)\,\mu(\dd t)<\infty ,
\end{equation}
where the two messages here are from independent trees. The same formula without $t$ integrates the selection probability to $b$ before division by two.

\begin{lemma}\label{optimal}
If $J$ is any random degree-$b$ edge set jointly invariant with the weighted tree, then
\[
       \frac12\E\sum_{v:ov\in J}t_{ov}\ge\beta_b .
\]
Equality implies $J=\calM_b$ almost surely.
\end{lemma}

\begin{proof}
Assume finite mean cost. Write $A_u,B_u$ for the scores of ranks $b,b+1$ at $u$, and $G_u=B_u-A_u>0$. For either rank $j$, the upper tail at $x>0$ equals $\ee^{-H(x)}\sum_{i=0}^{j-1}H(x)^i/i!$, and the lower tail at $-x$ is bounded by $H(-x)$. Thus both scores have finite absolute first moments by Section~\ref{tree}. The outgoing message $Y_{u\to v}$ equals $B_u$ on selected edges of $\calM_b$ and $A_u$ on all others. Thus the sums of absolute outgoing messages over $J$ and $\calM_b$ are integrable at the root. So are the sums of incoming messages by \eqref{mtp}. Adding the marks in \eqref{factor} to $J$ preserves invariance because they are functions of the rerooted weighted components.

Write $D_{uv}=\ind_{\{uv\in J\}}-\ind_{\{uv\in\calM_b\}}$. Since $D_{uv}=D_{vu}$, \eqref{mtp} gives $\E\sum_v D_{ov}Y_{v\to o}=\E\sum_v D_{ov}Y_{o\to v}$. Consequently the expected incident cost difference is
\begin{equation}\label{swap}
 \E\sum_{v\sim o}
   (\ind_{\{ov\in J\}}-\ind_{\{ov\in\calM_b\}})
                  (R_o(v)+Y_{o\to v}).
\end{equation}
Every removed edge has $R_o(v)+Y_{o\to v}\le A_o+B_o$ and every added edge has this sum at least $A_o+B_o$. Their numbers agree. Equality in expectation therefore requires that at every vertex of disagreement precisely the rank $b$ edge is removed and the rank $b+1$ edge is added. At such a vertex the two disagreement edges have slacks $-G_u$ and $G_u$. Each disagreement vertex has degree two in the symmetric difference and there are no finite cycles on the tree. By symmetry of the slack, the disagreement graph consists of doubly infinite paths with constant positive gap and alternating signs.

\paragraph{Excluding a stationary path of disagreements.}
Suppose the root has positive probability of disagreement. On this event, let $\tau_+$ and $\tau_-$ reroot at the unique neighbor along a positive and a negative disagreement edge, respectively. Applying \eqref{mtp} to a bounded nonnegative test of the second vertex times the indicator of the specified sign shows that both maps preserve the law conditional on root disagreement. Follow the signs $+,-,+,-,\ldots$. The path never backtracks and hence goes to descendants. Just after the first positive step the rooted law is still the conditional law. Subsequent vertices reached just after positive steps are obtained by iterating $\tau_+\circ\tau_-$. Apply Poincar\'e recurrence to the sets
\[
              \{|A_o|\le m,\ G_o\ge 1/m\},\qquad m=1,2,\ldots.
\]
Their union has full conditional measure, so almost surely one of these sets is visited infinitely often. The gap is constant along the path.

We now rule out the required paths under the original \emph{unmarked} tree law. At a vertex reached along the path, the parent edge occupies rank $b$ or $b+1$. Removing it shifts the other disagreement edge to rank $b$ among the children alone. Once the initial child is given, this determines the rest of a descending chain without using $J$. Write $Y,Y^+$ for child scores of ranks $b,b+1$. When the incoming edge is positive, it was rank $b+1$ before deletion, so
\begin{equation}\label{gaptest}
              Y=A_u,\qquad Y^+-Y\ge G_u .
\end{equation}

We verify the conditional gap estimate along this chain. Fix a child by its original length index and start in its descendant tree. This tree has the ordinary law. At a current vertex, conditional on the $b$th child score $Y=y$, the process of scores strictly above $y$ is Poisson with the original intensity restricted to $(y,\infty)$. In particular the chance that $Y^+-Y\ge1/m$ equals
\[
               \exp\{-[H(y+1/m)-H(y)]\}.
\]
On $|y|\le m$ this is bounded by $\rho_m<1$ by continuity and strict increase of $H$. The chosen child is biased by its score, so we must verify what this conditioning reveals about later gaps. Mark every child by its full descendant tree $T$. Changing variables from length to score gives joint intensity
\[
 \ind_{\{z+Y_b(T)>0\}}d(z+Y_b(T))^{d-1}\,\dd z\,\Prb(\T\in\dd T).
\]
Denote its density factor by $a(z,T)$ and the ordinary tree law by $\mathsf P$. The joint law of the $b$th score and its mark has the additional factor $\ee^{-H(z)}H(z)^{b-1}/(b-1)!$, the probability of exactly $b-1$ lower scores. The conditional law of the chosen mark is consequently
\[
       \mathcal L(T_{\rm chosen}\mid Y=y)(\dd T)
        =\frac{a(y,T)}{H'(y)}\,\mathsf P(\dd T)
        \quad\text{for almost every }y\text{ under the law of }Y .
\]
Here $0<H'(y)<\infty$ almost surely by absolute continuity and the derivative formula, also when $d<1$. Conditional on $y$, the process above $y$ is independent of the chosen mark. As $a(y,T)$ depends on $T$ only through $Y_b(T)$, specifying this next message leaves the selected subtree with its ordinary law conditional on that message. Thus, revealing the current gap and the next message at each step, the same gap bound holds given all previously revealed data and the current message. We have never conditioned a gap estimate on $J$ or on disagreement.

For a fixed parity let $\tau_j$ be the $j$th visit to $|Y|\le m$ on that parity. A visit is decided before revealing its gap. Conditioning at $\tau_j$ (or summing over its possible finite values) shows that the probability of $\tau_j<\infty$ and success of all first $j$ gap tests is at most $\rho_m$ times the corresponding probability for $j-1$. The bound $\rho_m^j$ excludes infinitely many visits with every test passed. Taking the countable union over $m$, the two parities and the initial child excludes the requisite paths even for a choice depending on all the marks. This contradicts \eqref{gaptest} and recurrence, proving uniqueness.
\end{proof}

\section{Local convergence of the finite optima}\label{finite}
A bounded neighborhood means a fixed number of graph steps using only edges with $X_e\le R$ for some fixed $R$. We retain the $X$ lengths on the edges seen. On the tree use the same convention with its Poisson lengths. A local rule is a bounded function of such a neighborhood, and when needed we choose it continuous except on a null set of the limiting measure. For a distinguished edge we delete it, grow neighborhoods on both sides, and supply its proposed length separately. Rules on cycles or intersecting neighborhoods may be extended arbitrarily, for instance by zero.

\subsection{Two forms of local convergence}
The unmarked graph at a uniform vertex converges on every bounded neighborhood to $\T$. Two distinct fixed vertices converge to independent trees. With a proposed edge singled out and deleted, its two endpoints likewise give independent trees. These statements follow by breadth-first exploration. The number of eligible edges from a newly visited vertex to undiscovered vertices is binomial with success probability $1-\exp(-R^d/n)$, and their lengths have conditional density proportional to $\exp(-x^d/n)$ with respect to $\mu$ on $[0,R]$. The explored size has bounded moments of each fixed order by domination by a finite-depth branching exploration with binomial offspring. After stopping at a fixed size the probability of a collision or an extra edge is $O(1/n)$. Removing this stopping rule gives the assertions. On a bounded exploration the binomial laws converge in total variation, as do the conditional length densities. Thus for any fixed bounded neighborhood the unmarked convergence can be taken in total variation after forgetting vertex names. In particular averages of bounded local vertex statistics converge in probability to their expectations on $\T$, by the two-root statement.

With any fixed number of binary edge marks the laws at a uniform root are subsequentially compact on these neighborhoods. Indeed, truncate the sizes, use compactness of the length intervals and finiteness of the mark sets, and take a diagonal subsequence over integer radii and cutoffs. The limits are consistent since cutoff and ordering ties are null. Every resulting marked tree satisfies \eqref{mtp}. First pass the finite identity to bounded continuous local tests supported on root edges of bounded length, using uniform integrability of their count. Such tests determine the corresponding finite measures, so a monotone class argument and increasing length cutoffs give the identity for all nonnegative tests.

For vertex-exchangeable markings, the measure rooted at a distinguished oriented edge of length at most $A$ converges along this subsequence. It is obtained by summing over such edges at the root, or equivalently by multiplying the law at a fixed ordered pair of distinct vertices by $n-1$ and restricting to $X_e\le A$, by exchangeability. In the unmarked limit this is the measure of two independent trees joined at length $t$, integrated against $\mu(\dd t)$ for $0<t\le A$.

\begin{proposition}\label{local}
The marks of $O_{n,b}$ at a uniform vertex converge on bounded neighborhoods to those of $\calM_b$. Also $\E L_{n,b}/n\to\beta_b$. For any fixed $A>0$ and $\eps>0$ there is a symmetric $\{0,1\}$-valued local rule $h(t,\mathcal U)$ with
\begin{align}
 &\int_0^A\E\big|h(t,\mathcal U_\infty)-I_b(t,\mathcal U_\infty)\big|^2\,\mu(\dd t)<\eps,\label{approxtree}\\
 &\limsup_n\int_0^A\E\big|h(t,\mathcal U_e)-I_{n,b,e}(t)\big|^2\,\mu(\dd t)\le\eps .\label{approxgraph}
\end{align}
Here $\mathcal U_e$ is the graph viewed from the endpoints of $e$ after deletion of that edge, and $\mathcal U_\infty=(\T_1,\T_2)$ consists of independent trees. The indicator $I_{n,b,e}(t)$ is the selection of $e$ when $X_e$ is set to $t$ with all other inputs unchanged, and
\[
 I_b(t,\mathcal U_\infty)=\ind_{\{t<Y_b(\T_1)+Y_b(\T_2)\}}.
\]
\end{proposition}

\begin{proof}
For any subsequential marked limit the degree is at most $b$ and is exactly $b$ almost surely. For example the expected number of selected incident edges above cutoff $A$ is $2n^{-1}\E\sum_{e\in O_{n,b}}\ind_{\{X_e>A\}}$. This vanishes in the iterated limit by \eqref{tail}. The limiting degree, bounded by $b$, therefore has expectation $b$. On bounded lengths $q_n(t)$ tends uniformly to $t$. Applying \eqref{tail} once more shows that the limit of the expected cost per vertex along the subsequence equals half the expected incident cost of its marks. Lemma~\ref{optimal} gives a lower bound $\beta_b$.

For the upper bound, the indicator $I_b$ is measurable in the two trees and $t$. On every finite length interval it can be approximated in $L^1(\mu\otimes\Prb)$ by symmetric binary local rules with null discontinuity set. For example use finite partitions given by bounded neighborhood shapes and ordered lengths in rational intervals, also partitioning the proposed length. Use both endpoint orders to make the partitions symmetric and threshold the conditional expectation at $1/2$. Increasing these partitions generates the full information up to interchange of endpoints. All boundaries are null since the Poisson lengths and the proposed length have densities. We may truncate the neighborhood sizes as well.

Fix a large $A$. Apply one such rule on edges of length at most $A$ and select no others. At each vertex of degree exceeding $b$ in the resulting graph delete all its incident edges simultaneously. The remaining degree is at most $b$. On the tree the expected number of incident errors before deletion is at most
\[
 \int_A^\infty \Prb(Y_b+\widetilde Y_b>t)\,\mu(\dd t)+\eps .
\]
Write $\eta_A$ for the integral in this bound. The expected number of false positives is at most $\eps$, since edges longer than $A$ are never proposed. If a vertex proposes $j>b$ edges, then $j\le(b+1)(j-b)$ and $j-b$ is at most its number of false positives. By \eqref{mtp}, deletion at both ends adds at most $2(b+1)\eps$ to the expected incident error. Write $D_o$ for the final degree. We have
\[
  b-\E D_o\le\eta_A+(2b+3)\eps,\qquad
  \tfrac12\E\sum_{\text{retained }ov}t_{ov}\le\beta_b+A\eps/2 .
\]
For fixed $A$ and fixed rule, both retained degree and incident cost are bounded local statistics. One may enlarge the length cutoff to include $A$ and take two extra steps to inspect proposals at adjacent vertices. Their finite averages converge in probability to the tree averages by the two-root argument and \eqref{uniform}.

For $b=2$, break each cycle by deleting one edge. If $C_n$ is their number, $C_n/n=o_{\Prb}(1)$. Indeed the fraction of vertices on cycles of length at most any fixed $r$ tends to zero by the tree limit at cutoff $A$, and longer cycles number at most $n/r$. Set $C_n=0$ for $b=1$. Writing $D_v$ for the retained degrees before cycle breaking, the deficit after breaking is exactly
\[
       k=\tfrac12\sum_{v=1}^n(b-D_v)+C_n .
\]
For matching this counts pairs of unmatched vertices. For a path forest it is $n$ minus the surviving edge count. Thus, for fixed $A,\eps$,
\[
 k/n\le \tfrac12\{\eta_A+(2b+3)\eps\}+o_{\Prb}(1),\qquad
 W(\text{remaining edges})/n\le\beta_b+A\eps/2+o_{\Prb}(1).
\]

Fix the constants in Lemma~\ref{repair} first, with $K_0>2(\beta_b+1)$ and the failure exponent large enough for Corollary~\ref{long}. For a target accuracy $\delta\in(0,1)$ choose $\lambda>0$ so that $Cz\log^\gamma(\ee/z)<\delta/2$ for all $0<z\le\lambda$. Next choose $A$ so $\eta_A<\lambda/2$, then choose $\eps$ so $(2b+3)\eps<\lambda/2$ and $A\eps<\delta/2$. With probability tending to one the budget applies and $k/n\le\lambda$. The case $k=0$ for matching needs no repair. Otherwise Lemma~\ref{repair} produces a feasible solution, a \emph{single} cycle for $b=2$, of cost at most $n(\beta_b+\delta)$. The bound $Kn/2$ on the good event and the fourth moment bound on its complement yield the upper bound in expectation. Lemma~\ref{optimal} now identifies every subsequential marked limit.

Finally, fix a rule as in \eqref{approxtree}. At the actual edge length, the error of this rule relative to the selected mark is a bounded test for the oriented edge measure, continuous almost everywhere in the limit. By that convergence its expectation, multiplied inside by $(n-1)\ind_{\{X_e\le A\}}$, tends to the integral in \eqref{approxtree}. Integrating out $X_e$, the finite expression is exactly
\[
 \int_0^A(1-1/n)\ee^{-t^d/n}\E|h(t,\mathcal U_e)-I_{n,b,e}(t)|^2\,\mu(\dd t).
\]
The density multiplier tends uniformly to one, proving \eqref{approxgraph}. This only gives an integrated estimate at forced lengths. No claim of pointwise convergence in $t$ is needed.
\end{proof}

\section{Resampling an edge}\label{resampling}

Fix $b$ and an edge $e$. Let $X'_e$ be an independent copy of its latent length $X_e$ and $L_{n,b}^{(e)}$ the cost with this one replacement. Write $\Delta_{b,e}=L_{n,b}-L_{n,b}^{(e)}$. The cost as a function of $X_e=x$ is
\begin{equation}\label{envelope}
      C+\min\{q_n(x),P\},\qquad
 P=\text{best cost avoiding }e
       -\text{best cost using }e\text{ with its length set to zero},
\end{equation}
where $C$ is the second cost. Both families are nonempty for large $n$. The indicator $I_{n,b,e}(x)$ is nonincreasing, with the same tie labels for every choice of $x$. Denote by $\theta$ the supremum of the set where it is one, using zero for the empty set. This threshold can be infinite and is independent of $X_e,X'_e$. In particular if $x<\theta$ the edge is selected, and if $x>\theta$ it is absent. For $P\le0$ the cost is constant on nonnegative lengths, including a possible tie at zero.

For a binary local rule $h$ as in Proposition~\ref{local} put
\[
  m_h(x,\mathcal U)=\int_0^A\ind_{\{x<t\}}h(t,\mathcal U)\,\dd t,\qquad
  \Delta^h_e=m_h(X'_e,\mathcal U_e)-m_h(X_e,\mathcal U_e).
\]
Note that the integration for the cost difference is against ordinary length measure, whereas the distribution of proposed lengths uses $\mu$.

\begin{lemma}\label{diff}
For each $b$ one can choose $A\to\infty$ and binary local rules $h=h_{b,A}$ such that
\begin{equation}\label{derror}
 \lim_{A\to\infty}\limsup_n n\,\E|\Delta_{b,e}-\Delta^h_e|^2=0.
\end{equation}
The same choices can be made to satisfy
\begin{equation}\label{terror}
 \int_0^\infty\E|m_h(x,\mathcal U_\infty)-m_b(x,\mathcal U_\infty)|^2
       \,\mu(\dd x)\longrightarrow0,\qquad
 m_b(x,\mathcal U_\infty)=(Y_b(\T_1)+Y_b(\T_2)-x)_+ .
\end{equation}
\end{lemma}

\begin{proof}
First truncate both arguments $X_e,X'_e$ in \eqref{envelope} at $A$, calling the resulting difference $\Delta^A_{b,e}$. We claim
\begin{equation}\label{taild}
 \lim_{A\to\infty}\limsup_n n\,\E|\Delta_{b,e}-\Delta^A_{b,e}|^2=0 .
\end{equation}
For any prescribed $D>0$ choose $R_n=C_D\log^\gamma(\ee n)$ large enough that
$\Prb(\theta>R_n)\le n^{-D}$ for large $n$. Indeed choose $C_D$ more than twice the constant for exponent $D+2$ in Corollary~\ref{long}. Independence gives
\[
  \Prb(\theta>R_n)\Prb(R_n/2<X_e<R_n)
   \le \Prb\{\exists f\in O_{n,b}:X_f>R_n/2\}\le n^{-D-2}.
\]
The second factor on the left is at least $c_dR_n^d/n$ for large $n$. Write $E_A=\Delta_{b,e}-\Delta^A_{b,e}$. Truncating two arguments of a nondecreasing function at the same upper cutoff preserves their order and reduces the difference in absolute value. Hence $|E_A|\le|\Delta_{b,e}|$ and
\[
 n\E[E_A^2\ind_{\{\theta>R_n\}}]
 \le n(\E|\Delta_{b,e}|^4)^{1/2} n^{-D/2}=o(1)
\]
for $D>C_4+2$ by Corollary~\ref{long}. This also covers $\theta=\infty$.

If $\theta<A$ the cost is already constant above $A$. If $\min(X_e,X'_e)>\theta$ then both original costs coincide and the truncated pair also agrees. Thus on $\theta\le R_n$ an error requires $\theta\ge A$ and $\min(X_e,X'_e)\le\theta$. The endpoint $\theta=A$ is included since the quantile may jump. For $0<\theta\le R_n$, taking $x\downarrow\theta$ from above in $P\le q_n(x)\le2x$ gives $P\le2\theta$, by \eqref{uniform} through $2R_n$. For $A\le\theta\le R_n$ we therefore have
\[
    n\E[E_A^2\mid\theta]\le
        4n\theta^2\Prb(\min(X_e,X'_e)\le\theta\mid\theta)
        \le 8\theta^{d+2}.
\]
Conversely $\exp(-\theta^d/n)\ge1/2$ for large $n$, so
\[
 \E[X_e^2\ind_{\{\theta/2<X_e<\theta\}}\mid\theta]\ge c_d\theta^{d+2}/n .
\]
Every such length selects $e$. The contribution to $n$ times the squared error in expectation is therefore bounded by
\[
 C_d n\,\E\left[X_e^2\ind_{\{X_e>A/2,\ e\in O_{n,b}\}}\right].
\]
By exchangeability this is $C_d n/\binom n2$ times the expected sum of $X_f^2\ind_{\{X_f>A/2\}}$ over $f\in O_{n,b}$. It tends to zero in the iterated limit by \eqref{tail}. This proves \eqref{taild}.

For fixed $A$, put $\delta_n=\sup_{[0,A]}|q_n(t)-t|$. In the truncated difference, replacing $q_n$ by the identity costs at most $2\delta_n$. The resulting difference is the integral of $\ind_{\{t<P\}}$ from $X'_e\wedge A$ to $X_e\wedge A$. Changing the integrand to $I_{n,b,e}(t)$ costs at most $2\delta_n$, because a discrepancy requires $|t-P|\le\delta_n$. Both errors vanish unless $\min(X_e,X'_e)<A$, an event of probability at most $2A^d/n$. Thus they cost $o(1)$ in the squared norm multiplied by $n$.

Replacing this last integrand by $h$ costs at most
\[
  2 A^{d+1}\int_0^A \E|I_{n,b,e}(t)-h(t,\mathcal U_e)|^2\,\dd t
\]
in the same squared norm. Indeed both $I_{n,b,e}(\cdot)$ and $h(\cdot,\mathcal U_e)$ are independent of the two sampled lengths. Apply Cauchy--Schwarz on $[0,A]$ and use the probability bound $2A^d/n$ above. To pass from \eqref{approxgraph} to ordinary length measure, the integrand is bounded by one on $[0,r]$, and on $[r,A]$ the density ratio is at most $\max(r^{1-d},A^{1-d})/d$. Thus for fixed $A$ take $r$ small, then choose the local error sufficiently small. This proves \eqref{derror}, for instance along the positive integer cutoffs, with the same sequence of cutoffs for both degrees.

The same estimate using \eqref{approxtree} works for the integral of the tree selection indicator up to $A$. Its untruncated integral from $x$ upward equals $m_b(x,\mathcal U_\infty)$. The square is integrable against $\mu$ in expectation since its integral for a given sum $s$ of messages equals $2(s_+)^{d+2}/((d+1)(d+2))$ by integration. Dominated convergence proves \eqref{terror}, choosing the local errors small enough for both conclusions.
\end{proof}

\section{The limiting covariance and the central limit theorem}\label{clt}

\subsection{Coupled neighborhoods}
For $u\in[0,1]$ construct two coupled trees as follows. At each common vertex use three independent Poisson processes of child lengths with intensities $u\mu,(1-u)\mu,(1-u)\mu$. Children from the first process are common to both trees, with the same construction repeated independently there. Each of the other two processes produces children private to one tree. Attach independent ordinary trees at private children. Make two independent copies of this construction, one for each endpoint of a deleted edge. Denote the pair of endpoint trees in the first environment by $\mathcal U^1$ and the pair in the second by $\mathcal U^2$. Each has the law of $\mathcal U_\infty$. Use $\E_u$ for this coupling. Define, for $b,c\in\{1,2\}$,
\begin{equation}\label{formula}
  (\Sigma_d)_{bc}
   =\frac12\int_0^1\int_0^\infty
      \E_u\big[m_b(x,\mathcal U^1)m_c(x,\mathcal U^2)\big]\,\mu(\dd x)\,\dd u .
\end{equation}
Finiteness follows from \eqref{terror} and Cauchy--Schwarz. The messages in a given tree are evaluated on that same tree for both degrees. Symmetry under exchange of environments gives $(\Sigma_d)_{bc}=(\Sigma_d)_{cb}$.

Give all edges independent uniform labels $U_g$ on $[0,1]$ for the exposure order, independent of all previous variables. At a distinguished edge $e$ with label set to $u$ construct two arrays off $e$ by
\[
 X^{e,i}_g=\begin{cases}
 X_g,&U_g<u,\\
 \widehat X^{e,i}_g,&U_g\ge u,
 \end{cases}
 \quad g\ne e,\quad i=1,2 ,
\]
where the $\widehat X^{e,i}_g$ here are fresh i.i.d.\ \emph{latent lengths} with the law of $X_g$, independent of the original data. At a common vertex and cutoff $R$, put $p=1-\exp(-R^d/n)$. A given candidate edge is short and shared with probability $up$. It is short in just one specified copy with probability $(1-u)p(1-p)$, or short from two fresh draws with probability $(1-u)p^2$. The last possibility disappears from a bounded exploration since $np^2\to0$. The conditional short length density in each of the other categories converges to $\mu(\dd x)/R^d$ on $[0,R]$. Thus the multinomial counts of the three surviving categories tend to independent Poisson variables of the required means. At a vertex visited by just one copy the marginal construction applies.

For two edges $e,f$ with disjoint endpoints use the same original $U,X$ and four independent fresh arrays, fixing $U_e=u,U_f=v$. The two pairs of neighborhoods converge to independent pairs with parameters $u,v$. To verify this, consider the union of the four graphs at cutoff $R$, deleting each distinguished edge only in its own pair. Conditional only on $u,v$, the four-entry vectors of lengths and deletion flags are independent across unordered edges. A vector gives a short edge in at least one copy with probability at most $4p$. In particular the two distinguished edges have this same upper bound in the other pair.

Explore the union from the four initial endpoints. For any fixed depth the explored size has uniformly bounded moments by binomial domination. Until $M$ vertices are discovered, the chance of an extra link between seen vertices or a collision is $O_R(M^2/n)$, by exposing an unordered edge vector only once. Off these events each new vertex has a unique parent edge in the union forest. The copies that can reach it are exactly those using the parent that were present at the preceding vertex. At a common vertex the offspring rule just computed applies, and at private vertices use the marginal rule. The vectors to the $n-O(M)$ remaining vertices are fresh. The limiting transitions therefore use independent point processes at distinct vertices and do not connect different initial roots. Taking $n\to\infty$ and then $M\to\infty$ proves the assertion. The one-edge argument uses the same exploration with two roots. This independence is a statement about local limits after averaging over the other labels.

\subsection{An exposure martingale}
Fix real coefficients $\alpha_b$ for the two costs, omitting $b=1$ for odd $n$. Given a common cutoff $A$, choose local rules in Lemma~\ref{diff} and put
\[
 m(x,\mathcal U)=\sum_b \alpha_b m_{h_{b,A}}(x,\mathcal U),\qquad
 D_e=m(X'_e,\mathcal U_e)-m(X_e,\mathcal U_e).
\]
The function $m$ is bounded, vanishes for $x\ge A$ and depends on a bounded neighborhood. Reveal the order labels at the outset and then the lengths $X_e$ in increasing order of the labels. Write $\F_{e-},\F_e$ for the information immediately before and after revealing $X_e$, respectively, and set
\[
 d_e=\E[D_e\mid\F_e],\qquad
 d_e^*=\E\left[\sum_b \alpha_b\Delta_{b,e}\mid\F_e\right].
\]
Conditional on the order labels the sequence of edges is deterministic. Exchanging $X_e,X'_e$ given the past gives zero conditional mean for both differences. The resampled cost conditional on $\F_e$ has the original conditional mean given $\F_{e-}$. Thus $d_e^*$ is the Doob increment and $\sum_e d_e^*=\sum_b\alpha_b(L_{n,b}-\E L_{n,b})$, since the order is independent of the costs. The locally computed $D_e$ need not be increments of any common cost function. Their projections $d_e$ are nonetheless martingale differences. Orthogonality and conditional Jensen give
\begin{equation}\label{martapprox}
 \E\left|\frac1{\sqrt n}\sum_e(d_e^*-d_e)\right|^2
 \le \frac1n\sum_e \E\left|\sum_b \alpha_b\Delta_{b,e}-D_e\right|^2 .
\end{equation}
By exchangeability the bound is $(n-1)/2$ times the one-edge mean square on the right. Hence \eqref{derror} makes it vanish as $n\to\infty$ followed by $A\to\infty$. We now hold $A$ and the rules fixed.

Put $\bar m_e(x)=\E[m(x,\mathcal U_e)\mid\F_{e-}]$ and let $\nu_n$ be the law of $X_e$. The deletion of $e$ ensures that the conditional law of its neighborhood is unchanged on revealing $X_e$. Thus $d_e=\int\bar m_e\,\dd\nu_n-\bar m_e(X_e)$ and its conditional variance is $\int\bar m_e^2\,\dd\nu_n-(\int\bar m_e\,\dd\nu_n)^2$. In particular
\begin{equation}\label{predict}
 V_e=n\E[d_e^2\mid\F_{e-}]
    =\int_0^A \bar m_e(x)^2\,\mu(\dd x)+O_{A,\alpha,d}(1/n),
\end{equation}
uniformly, by \eqref{uniform} and $\nu_n([0,A])\le A^d/n$. In particular $V_e$ is uniformly bounded. Define
\[
 v(m)=\frac12\int_0^1\int_0^A
          \E_u[m(x,\mathcal U^1)m(x,\mathcal U^2)]\,\mu(\dd x)\,\dd u .
\]
Write $\mathcal U^{e,i}$ for the deleted neighborhoods from the two constructed copies at $u=U_e$. Put
\[
 J_e=\int_0^A m(x,\mathcal U^{e,1})m(x,\mathcal U^{e,2})\,\mu(\dd x),
 \qquad \mathcal G=\sigma((X_g,U_g)_g).
\]
Given $\mathcal G$, the two arrays are independent completions of the prefix preceding $e$. The unused original lengths are ignored. Consequently $\E[J_e\mid\mathcal G]=\int_0^A\bar m_e(x)^2\,\mu(\dd x)=V_e+O(1/n)$. The one-edge limit gives $\E V_e\to2v(m)$ by integration over $U_e$. The local rules can be taken from the finite partitions in Proposition~\ref{local}. All discontinuity boundaries are null in each marginal, also under joint exploration. One can integrate the proposed lengths in $m$ last by bounded convergence.

For disjoint $e,f$, the variables $J_e,J_f$ are conditionally independent given $\mathcal G$ because they use different fresh arrays. Thus
\[
     \E[V_eV_f]=\E[J_eJ_f]+O(1/n)\longrightarrow4v(m)^2
\]
by the four-copy convergence and independence of $U_e,U_f$. This step does not assume independence of the two exposure prefixes. There are $O(n^3)$ ordered pairs sharing a vertex, diagonal pairs included. Their total contribution after division by $n^4$ vanishes by uniform boundedness. All other covariances are equal and $o(1)$. Since $\binom n2/n^2\to1/2$ we obtain
\begin{equation}\label{variation}
      \frac1n\sum_e\E[d_e^2\mid\F_{e-}]
       =\frac1{n^2}\sum_e V_e\ \longrightarrow\ v(m)
        \qquad\text{in }L^2 .
\end{equation}

For completeness, let $z_j$ be the $d_e/\sqrt n$ in exposure order and $w_j$ their conditional second moments given the past. We have $\max|z_j|\le C/\sqrt n$ and $\sum_j w_j\le C$ deterministically at fixed rules. For real $t$, Taylor expansion gives
\[
 \left|\E[\exp(\mathrm i t z_j+t^2w_j/2)\mid\text{past}]-1\right|
 \le C_t(n^{-1/2}w_j+w_j^2).
\]
The modulus of every partial product is bounded by $\exp(Ct^2/2)$. Since $\max_j w_j\le C^2/n$, the sum of the error bounds is $O_t(n^{-1/2})$. Telescoping the partial products and conditioning at each step gives
$\E\exp(\mathrm i t\sum z_j+(t^2/2)\sum w_j)\to1$.
The bounded variable $\exp((t^2/2)\sum w_j)$ converges in $L^1$ to $\exp(t^2 v(m)/2)$ by \eqref{variation}. Replacing it by this constant yields the normal characteristic function for $\sum z_j$. Also $\E(\sum z_j)^2=\E\sum w_j\to v(m)$.

\subsection{Passage to the limit and nondegeneracy}
By \eqref{terror} and Cauchy--Schwarz, $v(m)\to\alpha^\top\Sigma_d\alpha$ as $A\to\infty$, since both coupled marginals are the original law for every $u$. Write $Z_n=n^{-1/2}\sum_e d_e^*$ and $Z_{n,A}=n^{-1/2}\sum_e d_e$. Both
\[
 |\E\exp(\mathrm i t Z_n)-\E\exp(\mathrm i t Z_{n,A})|
 \le |t|\,\norm{Z_n-Z_{n,A}}_2,\qquad
 \left|\norm{Z_n}_2-\norm{Z_{n,A}}_2\right|\le\norm{Z_n-Z_{n,A}}_2
\]
allow passage to the iterated limit by \eqref{martapprox}. The Cram\'er--Wold theorem and polarization give \eqref{joint} and convergence of the covariance matrices. The same argument with only the tour throughout works for all $n$.

To check strict positivity, let $m_*(x,\mathcal U)=\sum_b \alpha_b m_b(x,\mathcal U)$. The function
\[
          u\longmapsto
          \int_0^\infty \E_u[m_*(x,\mathcal U^1)m_*(x,\mathcal U^2)]\,\mu(\dd x)
\]
is nonnegative and continuous at $u=1$. For local approximants nonnegativity follows by the conditional-square representation at fixed $U_e=u$ in \eqref{predict}. Continuity there follows because bounded neighborhoods in the two trees agree with probability tending to one as $u\uparrow1$, by the construction with common children. Both conclusions pass to the limit by uniform approximation of the displayed integral via \eqref{terror}.

At $u=1$ the integral is the squared norm of $m_*$. Each $m_b$ has positive norm. If a linear combination with both coefficients nonzero vanishes, then almost surely the two functions of $x>0$ of the form $(s_b-x)_+$ must have identical positive supports, including the case where both supports are empty. This follows by continuity and full support of $\mu$. But the expected $\mu$-measure of that support is $b$ by \eqref{beta} and the degree identity, so these expectations are different. Thus the norm is positive for nonzero test coefficients. Integration near $u=1$ proves positive definiteness and completes the proof of Theorem~\ref{main}. \qed

\section{An integral for each limiting variance}\label{explicit}

For either degree $b$, suppress the subscript $b$ on $S,H$. We eliminate the coupling parameter from the corresponding diagonal entry in \eqref{formula}. Define
\[
 f_b(h,k,z)=\ee^{-h-k+z}
 \begin{cases}
 1,&b=1,\\
 (1+h-z)(1+k-z)+z,&b=2.
 \end{cases}
\]
For $0\le z\le h\wedge k$ this is the probability that two Poisson counts, of means $h,k$ and with common Poisson part of mean $z$, are both less than $b$. The derivative in $z$ is $\ee^{-h-k+z}$ for $b=1$ and $\ee^{-h-k+z}\{(h-z)(k-z)+z\}$ for $b=2$. Both are nonnegative. Put
\[
 D_b(h,k)=\int_0^h f_b(h,k,z)\,\dd z-\tfrac12 h\,h_b(k),\qquad 0\le h\le k .
\]
In particular, writing $J(h)=(2+h)\ee^{-h}$, integration gives
\begin{align}
 D_1(h,k)&=\ee^{-k}(1-\ee^{-h}-h/2),\nonumber\\
 D_2(h,k)&=\ee^{-k}\big\{(k+2)(2-J(h))-(k+3)h/2\big\}.
 \label{kernels}
\end{align}
For example, the integral of $f_2$ from $0$ to $h$ is $\ee^{-k}\{(k+2)(2-J(h))-h\}$. Subtracting $h\,h_2(k)/2$ gives the second line. Since $0\le f_b(h,k,z)\le h_b(k)$, we also have $2|D_b(h,k)|\le h\,h_b(k)$.

\begin{proposition}\label{formula2}
For $b=1,2$ the limiting variance is
\begin{equation}\label{diagonal}
        (\Sigma_d)_{bb}=2\int_{x<y}D_b(H(x),H(y))\,\dd x\,\dd y .
\end{equation}
\end{proposition}

\begin{proof}
For one pair of coupled trees from Section~\ref{clt}, set
\[
 Q_u(x,y)=\Prb_u(Y_b^1>x,Y_b^2>y),\qquad
 (\mathcal K Q)(x,y)=\int_0^\infty Q(t-x,t-y)\,\mu(\dd t).
\]
Poisson splitting at the root gives
\begin{equation}\label{qu}
       Q_u=f_b(H(x),H(y),u\mathcal K Q_u).
\end{equation}
Indeed a child can contribute to the common count only if it is shared and both scores fall below their respective thresholds. The operator $\mathcal K$ is symmetric for integration in $x,y$, by the reflection $(x,y)\mapsto(t-x,t-y)$.

For every $x,y$, $Q_u(x,y)$ is continuous and nondecreasing in $u$. To check continuity approximate each threshold event by a bounded neighborhood event with arbitrarily small probability error, uniformly in $u$ by the marginal laws. Couple two nearby parameters by keeping the common part of each of their three Poisson intensities, adding independent residual points. The probability of a discrepancy on any fixed depth and length cutoff tends to zero by truncating the explored size first.

For monotonicity put independent messages of the correct marginal at depth $j$ in the two trees, even at shared vertices. The joint root tails are obtained by $j$ iterations of the right side of \eqref{qu} from $S(x)S(y)$. Each iterate is nondecreasing in $u$, since $\mathcal K$ preserves order and $f_b$ is nondecreasing in $z$. They converge to $Q_u$. Indeed in each marginal the true and the resampled threshold indicators are conditionally independent with the same conditional mean $p_j$ given the first $j$ levels. Their discrepancy probability is $2\E[p_j(1-p_j)]\to0$ by Proposition~\ref{messages} and martingale convergence. The probability of an error for the pair is bounded by the sum of the two marginal probabilities.

Write $\langle P,Q\rangle=\int_{\R^2}P Q$. The identity
\[
          (Y+Y'-t)_+=\int_\R\ind_{\{Y>x\}}\ind_{\{Y'>t-x\}}\,\dd x
\]
and independence across the two endpoints yield
\[
       (\Sigma_d)_{bb}=\tfrac12\int_0^1\langle Q_u,\mathcal K Q_u\rangle\,\dd u .
\]
All mixed products here are dominated by $Q_1\mathcal K Q_1$, which has finite integral by the squared norm calculation in Lemma~\ref{diff}. Pointwise, $Q_1(x,y)=S(\max(x,y))$ and $\mathcal K Q_1=H(\min(x,y))$.

For fixed $x,y$, the function $u\mapsto u\mathcal K Q_u(x,y)$ is nondecreasing. It is continuous by domination by $Q_1(t-x,t-y)$ in the length integral. It starts at zero. For a partition of $[0,1]$ of vanishing mesh, the sum over its consecutive intervals $[u,v]$ of
\[
 \frac{Q_u+Q_v}{2}\big(v\mathcal K Q_v-u\mathcal K Q_u\big)
\]
converges pointwise to $\int_0^{\mathcal K Q_1} f_b(H(x),H(y),z)\,\dd z$. Indeed this is the trapezoid sum in the new variable $z=u\mathcal K Q_u(x,y)$ by \eqref{qu}. Flat segments make zero contribution. The sum is bounded by $Q_1\mathcal K Q_1$. On integrating first, symmetry makes each summand equal to
\[
 \tfrac12\big(v\langle Q_v,\mathcal K Q_v\rangle
             -u\langle Q_u,\mathcal K Q_u\rangle\big)
             +\tfrac12(v-u)\langle Q_u,\mathcal K Q_v\rangle .
\]
The first terms telescope and the second terms sum in the limit to $(\Sigma_d)_{bb}$ by dominated convergence. Subtract the telescoping term and restrict by symmetry to $x<y$ to obtain \eqref{diagonal}.
\end{proof}

\subsection{The case of unit pseudo-dimension}
For $d=1$ we have $H'(x)=h_b(H(-x))$. Put $J_b(h)=\int_h^\infty h_b(v)\,\dd v$. Differentiation and the limits at infinity give
\begin{equation}\label{ode}
 J_b(H(x))+J_b(H(-x))=b,\qquad
 \frac{\dd x}{\dd h}=w_b(h)=
 \frac1{h_b(J_b^{-1}(b-J_b(h)))},\qquad h=H(x).
\end{equation}
Here $J_1(h)=\ee^{-h}$ and $J_2=J$. In particular
\begin{equation}\label{quad}
       (\Sigma_1)_{bb}=2\int_0^\infty\int_0^k
                   D_b(h,k)w_b(h)w_b(k)\,\dd h\,\dd k .
\end{equation}
For matching, $H(x)=\log(1+\ee^x)$ follows from \eqref{ode} and $J_1(H(0))=1/2$. Integrate \eqref{diagonal} in $y$ first, using $\int_x^\infty S(y)\dd y=H(-x)$, and put $p=1-\ee^{-H(x)}$. This gives
\begin{align}
 (\Sigma_1)_{11}
 &=2\int_0^1\frac{(-\log p)(p+\tfrac12\log(1-p))}{p(1-p)}\,\dd p
 =2\{\zeta(2)-\zeta(3)\} .\label{matchconst}
\end{align}
For the last equality, expand the nonnegative series and integrate term by term to obtain
\[
 \int_0^1\frac{-\log p}{1-p}\,\dd p=\sum_{j\ge1}j^{-2},
 \qquad
 \int_0^1\frac{\log p\log(1-p)}{p}\,\dd p=\sum_{j\ge1}j^{-3}.
\]
The second integral is unchanged on replacing the denominator by $1-p$, by reflection. With $n=2N$ and $a=1$ our variance is asymptotic to $(\zeta(2)-\zeta(3))/N$. This agrees with the coefficient predicted by Malatesta, Parisi and Sicuro \cite[Eq.~(19)]{MPS}. Their expression uses a limiting center. We assert the variance asymptotic about the actual mean and make no estimate of the finite-size bias.

For tours the independent enclosure in Appendix~\ref{certificate} gives
\begin{equation}\label{decimals}
       3.7327078940<(\Sigma_1)_{22}<3.7327078942 .
\end{equation}
A direct numerical check of \eqref{quad} uses $k=60s^5$, $h=kt^5$ and a product Gauss--Legendre rule with $160$ points per variable on the unit square. The first-order constant in \eqref{beta} can also be computed as
\[
         \beta_b=\tfrac12\int_0^\infty h\,h_b(h)w_b(h)\,\dd h .
\]
Indeed $\int_\R S(x)H(x)\dd x=\E[(Y_b+\widetilde Y_b)_+^2]/2$ by \eqref{H} and independence. This gives $\beta_2\approx 2.041548$. Only the integral formulas enter the probabilistic arguments.

\section{Independence of perturbations on disjoint edges}\label{response}

The proof of the central limit theorem used a local approximation for a single resampling at a time. We give a further consequence that explicitly separates the cost effects of finitely many edge perturbations. The scale matters because an ordinary edge has a vanishing chance of being selected. We put the specified edges on the scale of edges in the optimum.

\begin{theorem}\label{perturb}
Fix $b\in\{1,2\}$, $k\ge1$ and $A>0$. Before observing the graph, specify $k$ edges $e_i$ with $2k$ distinct endpoints. Set their scaled costs $W_{e_i}$ to $z_i$, leaving all other lengths unchanged, and let $C_n(z)$ be the resulting minimum scaled cost. In the uniform topology on $[0,A]^k$,
\begin{equation}\label{responseformula}
 C_n(z)-C_n(0)\ \law\
       \sum_{i=1}^k \min\big\{z_i,(Y_{b,i}+\widetilde Y_{b,i})_+\big\},
\end{equation}
where the $2k$ messages on the right are independent with the law of $Y_b$. In particular the mixed second differences in distinct specified coordinates tend uniformly to zero in probability.
\end{theorem}

\begin{proof}
We first explain why the one-edge local approximation remains valid in mean when the other specified edges are also short. Write $p_n=\Prb(X_e\le A)$, so $np_n\to A^d$. At a fixed edge $e_i$ let $D_i$ be the absolute error of the rule in Proposition~\ref{local} for the actual selection at its actual latent length. We can make
$\limsup_n \E[D_i\mid X_{e_i}\le A]$ arbitrarily small.

Let $\mathcal D$ be the ordered $(k-1)$-tuples of vertex-disjoint edges outside the two endpoints of $e_i$. Put
\[
 Z_i=\frac{1}{|\mathcal D|p_n^{k-1}}
   \sum_{\mathbf f\in\mathcal D}\prod_{f\in\mathbf f}\ind_{\{X_f\le A\}} .
\]
Permutations fixing the endpoints of $e_i$ preserve the joint law and the definition of $D_i$, including the tie rule. Thus
\[
 \E[D_i\mid X_{e_j}\le A\ \forall j]
      =\E[D_i Z_i\mid X_{e_i}\le A].
\]
We do not need independence of $D_i$ and $Z_i$. The latter is independent of $X_{e_i}$ and has mean one. In its second moment contributions from tuples sharing no edge factor, even if they share vertices. For exactly $j\ge1$ shared edges, the fraction of pairs is $O_k(n^{-2j})$ since $2j$ endpoints are prescribed, and the probability ratio is $p_n^{-j}$. Hence $\Var Z_i=O_{A,k,d}(1/n)$. Since $0\le D_i\le1$, the extra conditioning changes the error by at most $\E|Z_i-1|=o(1)$. The empty tuple gives $Z_i=1$ for $k=1$.

Equivalently, we may sample the $k$ latent lengths independently from $\mu$ restricted to $[0,A]$ and normalized, since the density ratio tends uniformly to one by \eqref{uniform}. In each local rule delete all $k$ distinguished edges from the input neighborhood and supply its own length separately. This changes its value with probability $o(1)$, since a bounded neighborhood started at one pair of endpoints reaches another such pair through ordinary edges with probability $o(1)$. Call the resulting environment $\mathcal U_i^0$. With this deletion the rules depend only on the unspecified lengths and their individual proposed arguments.

Let
\[
       H_n(z)=\sum_{i=1}^k\int_0^{z_i} h(t,\mathcal U_i^0)\,\dd t .
\]
We show that for every $\eps>0$, the limiting upper probability of $\|C_n-C_n(0)-H_n\|_\infty>\eps$ can be made arbitrarily small by sufficiently accurate rules. Sample $x,y$ independently from the normalized product measure $\rho$ above, independently of the graph. Change one coordinate at a time from $x$ to $y$. First use the actual proposed costs $q_n(x_i),q_n(y_i)$. As in Lemma~\ref{diff}, the increment at coordinate $i$ differs by at most $4\delta_n$ from the integral of its selection indicator from $x_i$ to $y_i$, holding other proposed lengths fixed. At this step the other coordinates, taken partly from $x$ and partly from $y$, have the original product law. Taking absolute values and integrating the error over $[0,A]$, the estimate just proved and the split at $r>0$ in Lemma~\ref{diff} make the expected replacement error arbitrarily small. Changing the costs to $x_i,y_i$ at the two endpoints of the full comparison costs at most $2k\delta_n$, since the optimum is one-Lipschitz for the sum norm.

Consequently, writing $G_n=C_n-H_n$, we can make $\limsup_n\E|G_n(x)-G_n(y)|$ arbitrarily small. The function $G_n$ is two-Lipschitz in the sum norm. Put $c=\inf_z\rho(B_1(z,\eps/8))>0$, with centers in the cube and balls in that norm. Positivity follows from a finite cover and full support. If the oscillation of $G_n$ exceeds $\eps$, the two balls at a maximizer and minimizer give
\[
    \int |G_n(x)-G_n(y)|\,\rho(\dd x)\rho(\dd y)
    \ \ge\ c^2\eps/2 .
\]
This proves the claim by averaging over the graph, since $H_n(0)=0$.

For each fixed rule the deleted neighborhoods converge to $k$ independent pairs of trees. Hence $H_n$ converges in distribution to the corresponding sum of integrals of the rule on these tree pairs. Indeed the finite partitions in Proposition~\ref{local} give convergence at any finite collection of arguments, and the uniform Lipschitz bound gives tightness in the uniform topology. As the approximation error tends to zero, the integrals converge in expected uniform distance to those of $I_b$, by \eqref{approxtree} and the same split at $r$. These last integrals give exactly \eqref{responseformula}. The assertion on mixed differences follows since the limit is additive in the coordinates.
\end{proof}

\subsection{Stability of the selected edges away from a perturbation}

Theorem~\ref{perturb} also controls the optimizer itself. The locations of the perturbed edges and the test vertex are fixed before sampling. Their new costs can depend on the entire graph.

\begin{theorem}\label{stable}
Fix $b$ and specify $k$ edges with $2k$ distinct endpoints as in Theorem~\ref{perturb}. Fix a vertex $v$ outside these endpoints. With probability tending to one, the following holds simultaneously for all assignments of nonnegative costs to the specified edges and all optimal solutions at those costs. The edges selected at $v$ are exactly those of the original optimum $O_{n,b}$.

The same conclusion holds simultaneously at all vertices within any fixed number of steps of $v$ along the original optimum, or along edges with original $X_e$ at most any fixed $R$.
\end{theorem}
\begin{proof}
Write $D$ for the set of specified endpoints. First test an additional edge $f=vw$ with $w\notin D$. We claim that conditional on $X_f\le A$ for any fixed $A>0$, with probability tending to one the status of $f$ is the same in every optimum for every choice of the specified costs.

Apply Theorem~\ref{perturb} to all $k+1$ edges with cutoff $B>A+1$. Write $C_n(z,t)$ for the scaled cost with $z$ on the first $k$ edges and $t$ on $f$. This random function is independent of $X_f$. On the cube put
\[
             P_n(z)=C_n(z,B)-C_n(z,0),\qquad z\in[0,B]^k .
\]
By \eqref{envelope}, $P_n(z)$ is the threshold for $f$ clipped to $[0,B]$. At $0<t<B$, every optimum uses $f$ if $t<P_n(z)$, and none uses it if $t>P_n(z)$. By \eqref{responseformula}, the minimum and maximum of $P_n$ converge jointly to the same random variable $\min(B,S_{k+1})$, where $S_i=(Y_{b,i}+\widetilde Y_{b,i})_+$. Conditional on $X_f\le A$, the independent cost $q_n(X_f)$ converges to a continuous law on $[0,A]$ by \eqref{uniform}. Its probability of lying in the closed interval between those extrema therefore tends to zero, by the closed-set bound for weak convergence applied to the joint triple of the two extrema and the cost. We have $0<q_n(X_f)<B$ almost surely under this conditioning for large $n$, by \eqref{uniform}. This proves the claim on the cube.

To remove the upper bound $B$, for each specified coordinate $i\le k$ take the supremum of the cost increase from $0$ to $B$ over the other $k$ coordinates in $[0,B]$. These suprema converge jointly to $\min(B,S_i)$ by the same theorem. If all are strictly less than $B$, every optimizer on each upper face avoids the edge at that face. Increasing any coordinates from $B$ to larger values thus preserves the entire set of optimizers, as is seen by first clipping all those coordinates to $B$. Indeed if an optimizer at the upper face used that edge, resetting its cost to zero would save at least $B$, a contradiction. When several coordinates are clipped, every minimizer avoids each clipped edge simultaneously, and all other solutions can only become more expensive. The limiting upper bound on the probability of failure is at most $\sum_{i=1}^k\Prb(S_i\ge B)$, again by the closed-set bound and independence of $X_f$. Letting $B\to\infty$ proves the claim.

There are fewer than $n$ possible test edges at $v$ and $n\Prb(X_f\le A)\to A^d$. By symmetry and a union bound, with probability tending to one every such edge of length $X_f\le A$ has stable status. The original optimum has an edge from $v$ to $D$ with probability at most $b|D|/(n-1)$. The probability that any of its edges at $v$ has $X_f>A$ tends to zero in the iterated limit by \eqref{tail}. Thus all $b$ original edges at $v$ persist, which proves the first assertion.

For the last assertion call the endpoints in $D$ and every vertex failing stability bad. The expected fraction of bad vertices tends to zero. In either original graph of the statement, the ball of any fixed radius about a uniform vertex has bounded second moment of its size, by the degree bound or the exploration in Section~\ref{finite}. The fraction of vertices within that radius of a bad vertex is bounded by the average of ball sizes multiplied by the bad-vertex indicators. Its expectation tends to zero by Cauchy--Schwarz. Exchangeability off $D$ gives the assertion for the specified $v$. The event of failure is measurable. For each of the finitely many feasible edge sets, being optimal for some assignment of the specified costs is feasibility of finitely many affine inequalities in those costs. One can eliminate these variables, or restrict to compact integer boxes and take their countable union.
\end{proof}

\appendix
\section{The tour variance in unit pseudo-dimension}\label{certificate}

This appendix verifies \eqref{decimals} by integer interval arithmetic. It is independent of the direct quadrature in Section~\ref{explicit}. No numerical claim is used in deriving the central limit theorem, the integral for its variance, or the perturbation results.

\subsection{Reduction to a differential equation}
Take $b=2$ and write $J(z)=(2+z)\ee^{-z}$, $J_3(z)=(3+z)\ee^{-z}$, $U(z)=2-J(z)$. For $x\ge0$ let $u=H(x)$, $v=H(-x)$, $p=\ee^{-u}$ and $r=\ee^{-v}$. Set
\[
 B(x)=\int_{-x}^x H(t)\,\dd t,\quad
 V(x)=2\int_{-x<s<t<x} D_2(H(s),H(t))\,\dd s\,\dd t .
\]
By \eqref{ode}, $J(u)+J(v)=2$, $u'=(1+v)r$ and $v'=-(1+u)p$. Hence
\[
 \int_{-x}^x U(H(t))\,\dd t=\int_{-x}^x J(H(t))\,\dd t=2x,
 \qquad \int_{-x}^x J_3(H(t))\,\dd t=4x-u+v .
\]
For the last identity, $(u-v)'=2-p-r$ and $J_3(z)=J(z)+\ee^{-z}$. By \eqref{kernels}, the boundary $t=x$ contributes $4xJ(u)-B J_3(u)$ to $V'$, and $s=-x$ contributes $4xU(v)-v(4x-u+v)$. Thus
\begin{align*}
 u'&=(1+v)r, &v'&=-(1+u)p, &B'&=u+v,\\
 p'&=-u'p, &r'&=-v'r, &
 V'&=8xJ(u)-BJ_3(u)-v(4x-u+v).
\end{align*}
Initially $B=V=0$ and $u=v$ is the unique solution of $J(u)=1$ in $(1,2)$.

\subsection{Error outside the square}
Put $\lambda=2/3$. Since $u'$ increases from $(1+u(0))/(2+u(0))>\lambda$ and is at most one, we have $\lambda x\le u\le x+2$. Therefore
\[
 S(x)\le(1+\lambda x)\ee^{-\lambda x},\qquad
 H(-x)=\int_x^\infty S(t)\,\dd t\le(x+3)\ee^{-\lambda x}.
\]
Use $2|D_2(H(s),H(t))|\le H(s)S(t)$ for $s<t$. On the region $s<-60$ integrate $S(t)$ first, giving $H(-s)$. On $t>60$ use
$\int_{-\infty}^t H(s)\,\dd s\le27/4+2t+t^2/2$.
Counting the overlap twice gives the valid upper bound
\begin{align*}
 |(\Sigma_1)_{22}-V(60)|
 &\le\int_{60}^\infty
 \left\{(x+2)(x+3)+(1+\lambda x)(27/4+2x+x^2/2)\right\}\ee^{-\lambda x}\,\dd x\\
 &=\tfrac{534717}{4}\ee^{-40}<6\cdot10^{-13}.
\end{align*}
The last comparison uses $\ee^{40}>\sum_{j=0}^{100}40^j/j!$.

\subsection{Validated integration on the square}
The error estimate for \texttt{Tour\_Variance\_Certificate.py} uses the following bounds. At every real center $x_0\in[0,60]$, the exact functions $u,v$ extend analytically to $|z-x_0|<1/8$ with each function differing from its center value by at most one. Indeed on a complex disk of radius one about $a\ge0$,
\[
 |(1+z)\ee^{-z}|\le(2+a)\ee^{1-a}\le 2\ee,\qquad
 |z\ee^{-z}|\le(1+a)\ee^{1-a}\le\ee.
\]
The Picard integral map in the two coordinates thus maps the unit ball of deviations into itself and contracts in the maximum norm by at most $\ee/8$. On this disk $|u|,|v|\le63$, $|J(u)|\le9$, $|J_3(u)|\le12$ and $|z|\le61$. Integrating $B'$ gives $|B|<8000$ on the real interval and its disks. In turn $|V'|<130000$ there, whence $|V|<10^8$ by integration from zero to the center and then to the point in the disk. Each of $u,v,B,V$ is therefore bounded by $10^8$ on these disks.

For a step of size $1/64$, the Cauchy coefficient bound gives an absolute remainder for each of these four Taylor expansions after degree $34$ of at most
\[
                 10^8\sum_{j=35}^\infty 8^{-j}
                   =10^8\,\frac{8}{7}\,8^{-35}.
\]
Use the variable $s=64(x-x_0)$ in the step. For each variable $f$ with derivative $f'=P$ in the original coordinate, the next coefficient is $[s^j]P/(64(j+1))$. All products are polynomial convolutions. At the end of the step sum the coefficients at $s=1$ and widen each interval by the stated remainder. The analytic bound applies to the true solution at every step. Interval evaluation encloses its coefficients even when the carried intervals contain other points.

The program uses closed intervals with endpoints in $2^{-192}\mathbb Z$ and rounds outward after every division and product. To evaluate $\ee^{-a}$ for $|a|\le64$, it first uses the degree $26$ exponential polynomial at $-a/4096$, enlarges by $2/(64^{27}27!)$, then squares twelve times. The initial value is bracketed by $146$ bisections. At each step $p,r$ are freshly enclosed from $u,v$. The calculation uses $3840$ steps, and gives the following outward bounds.
\[
\begin{array}{c|cc}
 x & \text{lower bound on } V(x) & \text{upper bound on }V(x)\\ \hline
 10&3.738662477574415&3.738662477574416\\
 30&3.732707894569778&3.732707894569779\\
 60&3.732707894068567&3.732707894068568
\end{array}
\]
Including the omitted region yields \eqref{decimals}.

\paragraph{Manuscript status.}
This AI-generated research draft has undergone an internal proof check. It has not been independently refereed or formally verified.

\end{document}